\documentclass[11pt,letterpaper]{article}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,booktabs,graphicx,microtype}
\usepackage[hidelinks]{hyperref}
\newcommand{\Z}{\mathbb Z}

\newcommand{\fn}[1]{\texttt{\small #1}}
\title{Exact spanning-tree and rooted-forest counts on a weighted periodic cubic lattice\\\large A Lean-verified Kirchhoff spectral product}
\author{Greg D. Partin\\Emergent Physics Lab\\\small \href{https://orcid.org/0009-0004-0327-6528}{ORCID 0009-0004-0327-6528}}
\date{January 4, 2027 --- Version 1.0}
\begin{document}
\maketitle
\begin{abstract}
We identify the literal indexed multigraph of a fixed, dimensionless weighted cubic stencil with its native scalar spatial difference. The periodic graph is connected for each positive integer side length. Indexed parallel copies are retained even when distinct directions reach the same periodic destination. An imported matrix-tree theorem identifies arbitrary boundary-root principal minors with integer forest counts. A complete finite Fourier basis diagonalizes the native graph Laplacian, whose eigenvalues are half the directed squared-jump symbol. The spanning-tree count is the product of its nonzero eigenvalues divided by the number of vertices; the coefficients of the full shifted determinant enumerate spanning forests with a marked root in each component. For side lengths at least two, the number of trees containing an individual indexed edge equals the number of forests rooted at its two endpoints. Exact tree counts for sides two, three and four, and aggregate two-marked-root counts for sides two and three, are machine-checked in Lean 4. The generic matrix-tree theorem and earlier finite Fourier results are reused with attribution. This work concerns static combinatorial properties of one stencil, not physical resistance, moving disturbances, field interactions, or empirical measurements.
\end{abstract}


\section{Geometry and the literal graph}
Let $L\geq1$ be an integer and $V=(\Z/L\Z)^3$, with $N=L^3$. The spatial stencil, called C19 in the source, has a central reference site, six directed face offsets and twelve directed edge offsets. A face offset has precisely one nonzero coordinate, equal to $\pm1$, and weight two; an edge offset has two such coordinates and weight one. Denote these eighteen offsets by $D$ and their weights by $w_d$. The center is not an additional edge. The scalar difference of the unchanged native geometry is
\begin{equation}
 (\mathcal L u)(x)=\sum_{d\in D}w_d\bigl(u(x)-u(x+d)\bigr).
 \label{eq:native}
\end{equation}
The coefficients are fixed by the imported geometry \cite{core}. This paper does not modify the action or use a time update, a source excitation or a coupling between fields.

Choose one orientation for each pair of opposite offsets. For each $x\in V$, give each chosen face offset two distinct indexed copies, and each chosen edge offset one. There are twelve indexed forward copies at each site and $12N$ edge labels in total. A spanning tree is a subset of these labels, not a subset of unordered endpoint pairs. In particular, for $L=2$, reversing a direction may coincide with the same periodic destination. The resulting distinct labels must not be collapsed: independent enumeration yields 96 labels on eight vertices, with four distinct copies for each of 24 unordered pairs.

For an indexed edge $e$ with tail $t(e)$ and head $h(e)$ let its incidence column be $b_e=\delta_{t(e)}-\delta_{h(e)}$. The incidence Laplacian $A=\sum_e b_e b_e^\mathsf{T}$ acts exactly as (\ref{eq:native}). This identity is proved by splitting the directed sum into forward and reverse pairs, using their equal weights. For $L=1$ the edge labels are loops and the incidence columns vanish; for $L\geq2$ every indexed edge is non-loop, and the diagonal is 24. All vertices are connected since the axis offsets generate each cyclic coordinate. Thus the proof uses the actual native graph, rather than a postulated unrelated Laplacian.

\section{Arbitrary marked roots and the matrix-tree theorem}
For a specified subset $B\subseteq V$, let $F(B)$ be the cardinality of spanning forests in which every component contains exactly one member of $B$. Every component is a tree; isolated vertices are permitted. The roots are marked by $B$, and each edge copy remains distinguished. Write $A_{V\setminus B}$ for the principal matrix on the complementary vertices. The verified integer identity is
\begin{equation}
 F(B)=\det A_{V\setminus B}.
 \label{eq:minor}
\end{equation}
This is not a new proof of the general matrix-tree theorem. The project specializes the indexed-network rooted-forest enumeration of S\'ebastien Sergenton \cite{theorie,whitney} to the native periodic network, preserving the original third-party proof provenance. In particular, $F(\varnothing)=0$ since the graph is nonempty, $F(V)=1$ (the empty forest), and $F(B)>0$ for every nonempty root set. If $B=\{b\}$, the forest is a connected spanning tree. The count $T_L=F(\{b\})$ is independent of $b$.

For each $r$ with $0\leq r\leq N$, define $F_r=\sum_{|B|=r}F(B)$. The roots are counted as marked choices: $F_r$ is not the number of unrooted forests with $r$ components. By the characteristic-polynomial principal-minor identity and (\ref{eq:minor}),
\begin{equation}
 P_L(z)=\det(zI+A)=\sum_{r=0}^N F_r z^r.
 \label{eq:forest}
\end{equation}
The sign is positive in this shifted determinant. Equivalently the coefficient of $z^{N-j}$ in $\det(zI-A)$ is $(-1)^j F_{N-j}$. The extreme and linear coefficients satisfy $F_0=0$, $F_N=1$ and $F_1=NT_L$, with positive coefficients for every $1\leq r\leq N$. These statements are verified for all positive finite side lengths, not inferred from the three small grids below.

\section{Finite Fourier diagonalization}
For a label $k\in V$ put $p_i=2\pi k_i/L$ using the canonical integer coordinate representatives. The finite character at $x$ is
\begin{equation}
 \phi_k(x)=\exp(2\pi i\,k\cdot x/L).
\end{equation}
The characters comprise a complex basis, including the constant character at $k=0$. The earlier finite periodic character and cosine results are credited to the quantum-speed-limit derivation \cite{qsl}. The native directed squared-jump symbol is
\begin{equation}
 \lambda(p)=\sum_{d\in D} w_d|1-e^{i p\cdot d}|^2.
 \label{eq:jump}
\end{equation}
The paired directions cancel the imaginary terms in the eigenvalue of (\ref{eq:native}), giving
\begin{align}
 A\phi_k&=\mu_L(k)\phi_k, & \mu_L(k)&=\tfrac12\lambda(p),\\
 \mu_L(k)&=24-4(a+b+c+ab+ac+bc),
 \label{eq:mu}
\end{align}
where $a=\cos p_1$, $b=\cos p_2$, $c=\cos p_3$. The factor $1/2$ is essential: the graph eigenvalue is not the directed squared-jump value. Each summand in (\ref{eq:jump}) is nonnegative; an axis offset guarantees $\mu_L(k)>0$ for $k\neq0$, while $\mu_L(0)=0$. The complete characteristic polynomial is $\det(zI-A)=\prod_{k\in V}(z-\mu_L(k))$. Hence the full shifted determinant in (\ref{eq:forest}) obeys
\begin{align}
 P_L(z)&=\prod_{k\in V}(z+\mu_L(k))
 =z\prod_{k\neq0}(z+\mu_L(k)), \label{eq:product}\\
 T_L&=\frac{1}{L^3}\prod_{k\neq0}\mu_L(k). \label{eq:treeproduct}
\end{align}
The root-independence and integer cofactor results establish that the real product in (\ref{eq:treeproduct}) equals the integer graph enumeration. For $L=1$ the product is empty, $T_1=1$, and $P_1(z)=z$. No asymptotic lattice or continuum limit is needed.

Taking the next coefficient of (\ref{eq:product}) proves the exact two-marked-root aggregate for $N\geq2$:
\begin{equation}
 F_2=NT_L\sum_{k\neq0}\mu_L(k)^{-1}.
 \label{eq:tworoot}
\end{equation}
This counts all unordered choices of two marked roots and all corresponding forests. It does not establish an electrical resistance, transport coefficient or any physical measurement.

\section{Single indexed-edge inclusion}
Let $L\geq2$ and $e$ be any indexed edge, with distinct endpoints. Define $I_e$ as the number of spanning trees containing the label $e$. The actual reduced incidence column for $e$ and the effect of deleting it are used to prove
\begin{equation}
 I_e=F(\{t(e),h(e)\}).
 \label{eq:edge}
\end{equation}
Deleting one label from the graph is not deleting every geometrically parallel copy. The argument partitions the original tree family by whether the selected label occurs, and relates the resulting difference of reduced determinants to the two-root principal minor. Figure 1 depicts the corresponding tree and forest relationship. The highlighted tree contains seven selected indexed edges; removing the selected copy gives two components with roots at the removed edge's endpoints.

\begin{figure}[htbp]
\centering
\includegraphics[width=.99\linewidth]{kirchhoff-forest-deletion.png}
\caption{Original static schematic of a spanning tree and the two marked roots obtained by removing one selected indexed edge. Faint face destinations are illustrative only: the full native graph also has periodic copies and edge-diagonal offsets. No physical flow is represented.}
\end{figure}
Every spanning tree contains exactly $N-1$ indexed labels; counting pairs of a tree and one of its labels in two ways gives
\begin{equation}
 \sum_e I_e=(N-1)T_L .
 \label{eq:doublecount}
\end{equation}
The count is independent of any chosen graphical embedding or physical interpretation.

\section{Exact finite instances}
The following counts are Lean-certified through exact rational cosine values and spectral products; multiplicities in the polynomials are finite character labels, not physical degeneracies. They can also be obtained by independent integer matrix arithmetic. The graph-Laplacian eigenvalues (rather than the doubled jump symbol) appear in the factors.
\begin{center}
\begin{tabular}{ccl}
\toprule
$L$ & $N$ & $P_L(z)$\\
\midrule
2&8&$z(z+24)^4(z+32)^3$\\
3&27&$z(z+18)^6(z+27)^{20}$\\
4&64&$z(z+12)^6(z+20)^{12}(z+24)^{12}$\\
&&$\qquad\cdot(z+28)^{30}(z+32)^3$\\
\bottomrule
\end{tabular}
\end{center}
Using (\ref{eq:treeproduct}) gives
\begin{center}
\begin{tabular}{cl}
\toprule
$L$ & Exact spanning-tree count $T_L$\\
\midrule
2 & $1,358,954,496$\\
3 & $2^6\,3^{69}$\\
4 & $2^{141}\,3^{18}\,5^{12}\,7^{30}$\\
\bottomrule
\end{tabular}
\end{center}
For $L=2$, the machine-checked value of $F_2$ is $2,831,155,200$. For $L=3$, it is
\[
 F_2=1,548,618,872,422,485,470,680,567,202,058,445,248.
\]
The independent red-team independently constructs the edge labels by coordinate support, computes degree and multiplicity histograms, and uses fraction-free Bareiss determinants on integer principal minors. It compares the products with cofactors for sides two, three and four, and sums all two-root minors for sides two and three. The full coefficient vectors are also computed. Numerical edge-class inclusion fractions in the accompanying red-team are arithmetic controls only; the formal statement is (\ref{eq:edge}), not a general class-specific probability formula. The exact side-four polynomial is verified; the paper does not label its independently computed two-root numerical output as a separate certified exact-constant theorem.

\section{Formal verification and reproducibility}
The standalone verified proof revision is \href{https://github.com/gpartin/LeanKirchhoffDerivation/tree/6e98cf9a78fec1b9c7986b5e79ae01b0a1a52390}{6e98cf9a78fec1b9c7986b5e79ae01b0a1a52390} \cite{owner}. It pins Lean 4.37.0, C19Core revision \href{https://github.com/gpartin/C19Core/tree/8a93eee2bf11813d8aabc2bec2dac035f96df7a2}{8a93eee2bf11813d8aabc2bec2dac035f96df7a2}, and Mathlib revision \href{https://github.com/leanprover-community/mathlib4/tree/b19a33db3379b26e9dd8e640ee93c4f0548fca0a}{b19a33db3379b26e9dd8e640ee93c4f0548fca0a}. The theorem chain is exposed in the \fn{KirchhoffC19} namespace. Representative audited endpoints are:
\begin{itemize}
\item \fn{laplacian\_mulVec\_eq\_nativeDifference}, \fn{periodic\_connected}: literal graph and connectivity.
\item \fn{reducedLaplacian\_det\_eq\_rootedForestCount}: arbitrary-root integer cofactors.
\item \fn{laplacian\_character}, \fn{laplacian\_charpoly}, \fn{treeCount\_real\_formula}: complete Fourier basis and tree product.
\item \fn{forestPolynomial\_eq\_product}, \fn{forestPolynomial\_coeff}, \fn{twoRoot\_spectral\_formula}: shifted determinant, all marked-root counts, and the two-root coefficient.
\item \fn{native\_tree\_inclusion\_eq\_endpoint\_forests}, \fn{native\_sum\_tree\_inclusions}: individual label deletion and double count.
\item \fn{two\_treeCount}, \fn{three\_treeCount}, \fn{four\_treeCount}: exact counts.
\end{itemize}
Reproduce the proof and independent arithmetic in a checkout of that exact revision:
\begin{verbatim}
lake build LeanKirchhoffDerivation
lake env lean Audit.lean
python redteam.py
\end{verbatim}
The direct owner run \href{https://github.com/gpartin/LeanKirchhoffDerivation/actions/runs/53577840452}{53577840452} succeeded, with 8,021 jobs, a complete production-environment axiom audit and the exact arithmetic red-team. The audit rejects admitted proofs, custom axioms and dependencies outside the usual Lean foundational axioms \fn{propext}, \fn{Classical.choice}, and \fn{Quot.sound}. The downstream port \href{https://github.com/LeanPool/lean-pool/pull/1886}{LeanPool PR \#1886} was submitted independently at signed revision \href{https://github.com/LeanPool/lean-pool/pull/1886/commits/50d090207bfa1899e212ae138f41dc375e66a5ab}{50d090207bfa1899e212ae138f41dc375e66a5ab}; its strict local precheck passed 8,144 build jobs, declaration lint of nine modules and 240 declarations, and the locked formalization validator. At manuscript preparation the upstream submission was pending review; owner proof success and local downstream checks do not imply upstream acceptance.

\section{Contribution, reuse and limits}
Kirchhoff's classical theorem, its arbitrary-root extension and finite Fourier theory are prior mathematics. The contribution is the exact specialization to the literal weighted native geometry, the half-symbol normalization, the complete finite counting chain, indexed-copy deletion and explicit instances. The generic matrix-tree provider is S\'ebastien Sergenton's Th\'eorie implementation. Its owner-resident compatible proof closure preserves the accepted Apache-2.0 copyright and notices; only import prefixes and local license references are adapted from the already-accepted LeanPool WhitneyTwoIsomorphism provider. The downstream port directly imports the accepted provider rather than copying its modules. The existing C19QuantumSpeedLimit character and cosine derivations are also reused rather than counted as new. New research and adapter code in the standalone repository is MIT-licensed. The manuscript and original schematic are released under CC BY-NC-ND 4.0, distinct from the proof-source licenses.

These theorems concern finite static graphs built from a specified model. They establish no dynamics, interacting-field solutions, electrical or physical resistance, gravitational or electromagnetic law, measured physical dispersion, or continuum limit. No parameter fitting, empirical comparison or new physical hypothesis enters the enumeration.

\textbf{AI disclosure.} Greg D. Partin directed the research and is responsible for the manuscript. ChatGPT and Codex assisted with mathematical development, Lean implementation, checking, red-teaming and manuscript preparation. The formal claims are grounded in the linked proof revision and verification, not solely in AI-generated prose.


\begin{thebibliography}{9}
\bibitem{owner} G. D. Partin, \emph{LeanKirchhoffDerivation}, verified standalone source, 2027. \href{https://github.com/gpartin/LeanKirchhoffDerivation/tree/6e98cf9a78fec1b9c7986b5e79ae01b0a1a52390}{Exact proof revision}.
\bibitem{core} G. D. Partin, \emph{C19Core}, fixed native spatial stencil and symbol. \href{https://github.com/gpartin/C19Core/tree/8a93eee2bf11813d8aabc2bec2dac035f96df7a2}{Pinned source}.
\bibitem{theorie} S. Sergenton, \emph{Th\'eorie}, indexed-network finite graph proofs. \href{https://github.com/s-sergenton-boop/Theorie/tree/db42eb07057354511734f0c5d3506e827d9e0de9}{Original source revision}.
\bibitem{whitney} S. Sergenton, \emph{LeanPool WhitneyTwoIsomorphism}, compatible Apache-2.0 indexed-network provider; module \fn{Reseaux.ForestEnumeration}. \href{https://github.com/LeanPool/lean-pool/tree/33daa335c431bd244765051dcaf10e7250669fa9/LeanPool/WhitneyTwoIsomorphism}{Exact reused source}.
\bibitem{qsl} G. D. Partin, \emph{C19QuantumSpeedLimit}, prior finite periodic character basis and cosine identity. \href{https://github.com/LeanPool/lean-pool/tree/2619861d4e5d89c935979c3e3d20bb463e855aa5/LeanPool/C19QuantumSpeedLimit}{Accepted source, PeriodicBasis and Band}.
\end{thebibliography}
\end{document}